\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.8cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz,microtype,xcolor}
\usepackage{placeins}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Prob}{\mathbb{P}}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\dist}{dist}
\definecolor{cA}{RGB}{214,208,245}
\definecolor{cB}{RGB}{250,214,190}
\definecolor{cC}{RGB}{196,230,205}

\title{Periods of a parallel sandpile on the square grid\\ with a moving boundary leak}
\newcommand{\authorname}{Ivan Pavlov}
\newcommand*{\orcidid}{0009-0007-8035-9871}
\author{\authorname\\[2pt]
  \small ORCID \enspace
  \ifx\orcidid\empty\texttt{XXXX-XXXX-XXXX-XXXX}\else
    \href{https://orcid.org/\orcidid}{\texttt{\orcidid}}\fi}
\date{23 December 2026}
\hypersetup{pdftitle={Periods of a parallel sandpile on the square grid with a moving boundary leak}}

\begin{document}
\maketitle

\begin{abstract}
A single leak performs a random walk along the perimeter of a rectangular grid. In each round all cells with at least four grains fire in parallel, and one grain is lost if the leaking cell fires. Almost surely the pile stabilizes or enters a lossless cycle of even period. On the $n\times n$ grid every even period up to $n^2$ occurs, and much longer periods are possible even at the minimum mass for sustained firing. At this mass the dynamics reverses all sinks of a grid orientation in parallel. We prove that the logarithm of the maximum period is asymptotic to $n\sqrt{(\log n)/3}$, both with and without the leak. The lower bound comes from packing circuits that carry independent waves. For the upper bound we show how critical cycles determine the period and how unit squares constrain these cycles on a grid. We also obtain the exact maximum period of parallel edge reversal on connected simple graphs of any given order.
\end{abstract}

\section{Introduction}

On a $9\times9$ board a sandpile can take $90$ rounds to return to its initial configuration, even with a leak moving along the boundary. In Example~\ref{ex:nine}, waves circulate around two nested rectangles in $30$ and $18$ rounds. The two patterns first return together after $\lcm(30,18)=90$ rounds. How do the waves keep their own periods when cells on the two rectangles can send grains to one another? How do they avoid a leak whose path is random?

\subsection*{The model}
Let $G=(V,E)$ be the grid graph of an $m\times n$ board, with $m,n\ge2$. Two cells are adjacent ($u\sim v$) if they share a side. Write $d(v)$ for the degree of $v$. At time $t$ the pile has $h_t(v)\in\Z_{\ge0}$ grains at $v$, and the \emph{leak} occupies a perimeter cell $\ell_t$. Every cell with at least four grains \emph{fires}, sending one grain to each neighbour. If the leaking cell fires, it loses one additional grain. All cells update simultaneously, so with $a_t(v)=\mathbf 1_{\{h_t(v)\ge4\}}$ we have
\begin{equation}\label{eq:update}
h_{t+1}(v)=h_t(v)-d(v)a_t(v)+\sum_{u\sim v}a_t(u)-\mathbf 1_{\{v=\ell_t\}}a_t(v).
\end{equation}
The leak then takes one step clockwise or anticlockwise along the perimeter cycle of length $2(m+n)-4$, choosing each direction with probability $1/2$ independently of the past. The pile is \emph{stable} when no cell can fire. Write $T$ for the first such time, with $T=\infty$ if the pile never stabilizes.

Omitting the last term of \eqref{eq:update} gives the \emph{lossless} dynamics. Conservation of the total number of grains makes this deterministic system eventually periodic. Throughout, the \emph{period} is the least eventual period of the height vector $h_t$ alone. A stable pile has period~$1$.

Colour the cells by $\kappa(r,c)=(r+c)\bmod 2$. The leak changes colour at every step, so
\begin{equation}\label{eq:leakcolour}
\kappa(\ell_t)\equiv\kappa(\ell_0)+t \pmod 2 .
\end{equation}

\begin{definition}
A lossless cycle is \emph{leak-safe} if there is an $\epsilon\in\{0,1\}$ such that no perimeter cell $v$ fires at any time $t\equiv\kappa(v)+\epsilon\pmod2$. If the leak starts on colour $\epsilon$, the cycle survives every possible path of the leak by \eqref{eq:leakcolour}.
\end{definition}

\subsection*{Main results}
\paragraph{The moving leak.}
From any initial state the pile almost surely stabilizes or enters a leak-safe cycle of even period (Theorem~\ref{thm:general}). Suppose we add one grain at $v$ to a board with three grains per cell. If the leak starts on the colour of $v$, the pile stabilizes almost surely. Otherwise no grain is lost and the eventual period is two. Thus a uniform initial leak gives each outcome probability $1/2$. This dichotomy extends to any nonempty set of additions on one colour, with at most $d(v)$ grains added at each $v$ (Theorem~\ref{thm:reset}). Two grains added on opposite colours can already give period six (Example~\ref{ex:two}).

\paragraph{Periods on the square grid.}
Every even integer from $2$ to $n^2$ occurs as a leak-safe period on the $n\times n$ board (Theorem~\ref{thm:alleven}). In these examples every cell fires once per period. To obtain longer periods we let each cell fire many times. We can do this with just $4n^2-|E|$ grains, the minimum mass of a non-stable lossless cycle (Remark~\ref{rem:minmass}). Every such minimum-mass cycle consists of \emph{token piles}. Each edge carries one token pointing to one end, and each cell $v$ holds $4-d(v)$ grains plus the number of tokens pointing to it. A round reverses all sinks of the resulting orientation.

Let $P(n)$ be the maximum lossless period of a token pile and $P_{\rm safe}(n)$ the maximum among leak-safe token cycles. Our main asymptotic result (Corollary~\ref{cor:grid}) is
\[
  \log P_{\rm safe}(n)\sim\log P(n)\sim n\sqrt{\frac{\log n}{3}}
  \qquad(n\to\infty).
\]
For the lower bound we pack circuits of lengths $6k_i$ so that waves on neighbouring circuits alternate across every connecting edge. Their joint period is exactly $6\lcm(k_1,\ldots,k_s)$ (Proposition~\ref{prop:family}). For the upper bound we show that the global period equals the least common multiple of the firing periods on certain cycles, called \emph{critical cycles} (Lemma~\ref{lem:critical}). On the grid, a mean interval of four rounds between firings forces period four. Larger mean intervals force a common divisor of at least six in the lengths of the critical cycles (Theorem~\ref{thm:gridupper}). For general leak-safe piles of period greater than two we obtain the mass bounds $4n^2-|E|\le\sum_v h(v)\le3n^2$ (Remark~\ref{rem:minmass} and Proposition~\ref{prop:mass}). The growth rate of the maximum period over this full range remains open.

\paragraph{Edge reversal on general graphs.}
Let $g(m)$ be Landau's function, the largest least common multiple of positive integers with sum at most $m$, with $g(0)=1$. Over all orientations of connected simple graphs on $N\ge3$ vertices, the maximum period of parallel edge reversal is
\[
 P^*(N)=\max\left\{3g\left(\left\lfloor\frac{N-1}{3}\right\rfloor\right),
 \ \max_{4\le p\le N}p\,g\left(\left\lfloor\frac{N}{p}\right\rfloor\right)\right\},
\]
where an empty maximum is zero (Theorem~\ref{thm:upper}). The term $N-1$ reflects the cost of connecting cycles when the mean interval is three rounds. In particular, $\log P^*(N)\sim\sqrt{N\log N/3}$.

\subsection*{Related work}
Replacing the firing threshold $4$ by $d(v)$ in the lossless dynamics gives the parallel chip-firing game of Bitar and Goles \cite{BitarGoles}. The possible periods are known for trees, cycles, complete graphs and complete bipartite graphs \cite{BitarGoles,DallAsta,Levine,Jiang}. Bagnoli et al.\ \cite{Bagnoli} report typically short periods in simulations on square lattices with periodic boundary conditions. Prisner \cite[Lemma~6.7 and Prop.~6.8]{Prisner} proved that on a strongly connected Eulerian multidigraph every divisor of the length of a directed cycle occurs as a period. We use his construction in Proposition~\ref{prop:onewave} and check the parity needed for leak-safety in Theorem~\ref{thm:alleven}.

Parallel edge reversal arose in distributed scheduling \cite{BarbosaGafni,MMZ88,MMZ}. Goles and Prisner \cite{GolesPrisner} discuss its relation to chip-firing. Malka, Moran and Zaks \cite[Lemma~7, Cor.~6, Thm.~4]{MMZ} proved that critical cycles evolve independently of the rest of the graph. Each local period therefore divides the global period. They proved that the global period equals the least common multiple of the local periods when the critical cycles cover the graph. By joining cycles of lengths $4a$ for prime powers $a$, they obtained a lower bound of $\exp(\Omega(\sqrt N))$ on the maximum period. Applying the prime number theorem also to their vertex count improves this bound to $\exp(\Omega(\sqrt{N\log N}))$.

Kiwi, Ndoundam, Tchuente and Goles \cite{Kiwi} joined cycles of lengths $3p$, for primes $p$, through one additional vertex. Each cycle carries equally spaced waves with one wave displaced by a single step. Their construction disproved conjectures of Bitar and Prisner and attains the leading constant for general graphs (Corollary~\ref{cor:kiwi}).

On a grid the edges between circuits are fixed. Two long parallel runs can have a connecting edge at every step. Sections~\ref{sec:token} and~\ref{sec:long} show how to choose the displacement of a wave and the relative phases of adjacent circuits so that the waves circulate independently even through turns. Section~\ref{sec:upper} removes the covering hypothesis of Malka, Moran and Zaks by an argument in firing times related to the cyclicity theorem for max-plus matrices \cite[Thm.~2.2]{NCB}.

\section{Eventual behaviour and bounds on the mass}

\begin{lemma}\label{lem:allfire}
In a lossless cycle that is not a stable pile, every cell fires.
\end{lemma}
\begin{proof}
If $v$ never fires, its height never decreases and hence is constant by periodicity. So $v$ receives nothing and no neighbour of $v$ ever fires. By connectivity no cell fires, and the pile is stable.
\end{proof}

\begin{theorem}\label{thm:general}
For every starting pile and every initial leak position, almost surely the process either stabilizes or enters a leak-safe lossless cycle of even period.
\end{theorem}
\begin{proof}
The number of grains never increases, so $(h_t,\ell_t)$ is a finite Markov chain and almost surely enters a closed recurrent class. No grain is lost there. Hence $h_t$ evolves deterministically and periodically inside the class. Suppose it is not stable, with period $p$.

Let a perimeter cell $v$ fire at time $t$ of the cycle. It then fires at $t+jp$ for all $j\ge0$. The leak can be at $v$ at any sufficiently late time of the parity allowed by \eqref{eq:leakcolour}, with positive probability. As nothing is ever lost, no time $t+jp$ has that parity. Therefore the cycle is leak-safe. Moreover $t$ and $t+p$ have the same parity, so $p$ is even. Such a $v$ exists by Lemma~\ref{lem:allfire}.
\end{proof}

\begin{remark}
Without the leak, odd periods occur. If all heights are at least $4$, every cell fires in every round and the period is $1$. The following $2\times3$ pile has period $3$.
\[
\begin{matrix}4&3&5\\5&3&4\end{matrix}\;\to\;\begin{matrix}3&5&4\\4&5&3\end{matrix}\;\to\;\begin{matrix}5&4&3\\3&4&5\end{matrix}\;\to\;\begin{matrix}4&3&5\\5&3&4\end{matrix}\,.
\]
\end{remark}

\begin{lemma}\label{lem:height}
In a lossless cycle of period greater than $1$, $4-d(v)\le h(v)\le d(v)+3$ for every cell. Hence the period is at most $\prod_v 2d(v)\le 8^{mn}$.
\end{lemma}
\begin{proof}
After firing, $v$ has at least $4-d(v)$ grains and cannot drop below that level. Lemma~\ref{lem:allfire} gives the lower bound. If $v$ does not fire at time $t-1$, then $h_t(v)\le3+d(v)$. So if $h_t(v)\ge d(v)+4$, then $v$ fired at time $t-1$ and $h_{t-1}(v)\ge h_t(v)\ge d(v)+4$. Going backwards around the cycle, $v$ fires in every round and its height never increases, so it is constant. Then all neighbours of $v$ fire in every round. A cell $u$ that always fires has, over one period, zero net change, so each of its neighbours also fires in every round. By connectivity all cells always fire, and the period is $1$.
\end{proof}

\begin{proposition}\label{prop:mass}
A leak-safe cycle of period greater than two has at most $3mn$ grains. In particular, if $s$ grains are added to the all-$3$ pile, at least $s$ grains must be lost before such a cycle can be reached.
\end{proposition}
\begin{proof}
Put $N=mn$ and $\sigma(v)=h(v)-(4-d(v))$. By Lemma~\ref{lem:height} this is a nonnegative configuration of ordinary parallel chip-firing, with the same firing sets. Over a period the firing counts are harmonic by \eqref{eq:update}, hence constant on the connected grid. The common fraction of rounds in which a vertex fires is at most $1/2$ by leak-safety at the perimeter. At equality the period is two. Indeed by the theorem of Jiang, Scully and Zhang \cite[Thm.~6.2]{JSZ}, no periodic binary firing word contains both $00$ and $11$ cyclically. With equal numbers of zeros and ones it must alternate, so every vertex fires once in two rounds and all heights return. Thus the fraction is strictly below $1/2$. Wang and Lannan \cite[Lemma~3.4]{WL} give $\sum_v\sigma(v)\le2|E|-N$, and adding back $4N-2|E|$ proves the claim.
\end{proof}

\section{Adding grains to a stable pile}

\begin{lemma}[Parity lemma]\label{lem:parity}
Let $\epsilon\in\{0,1\}$. Suppose $h_0(v)\le3+d(v)$ for cells with $\kappa(v)=\epsilon$ and $h_0(v)\le3$ for all other cells. Then a cell $v$ can fire at time $t$ only if $t\equiv\kappa(v)+\epsilon\pmod2$, for every leak path.
\end{lemma}
\begin{proof}
Call $v$ \emph{active} at time $t$ if $t\equiv\kappa(v)+\epsilon\pmod2$. We show by induction that $h_t(v)\le3+d(v)$ for active cells and $h_t(v)\le3$ for inactive ones. If $v$ is active at time $t$, its neighbours are inactive and do not fire. If $v$ fires, its height drops to at most $3$. Otherwise it already had at most $3$ grains. So $h_{t+1}(v)\le3$. If $v$ is inactive at time $t$, it does not fire and receives at most $d(v)$ grains, so $h_{t+1}(v)\le3+d(v)$.
\end{proof}

\begin{theorem}\label{thm:onecolour}
Obtain $h_0$ from a stable pile by adding grains only at cells of colour $\epsilon$, with at most $d(v)$ grains added at each cell $v$.
\begin{enumerate}
\item If $\kappa(\ell_0)=\epsilon$, then $T<\infty$ almost surely, and $\mathbb E\,T<\infty$.
\item If $\kappa(\ell_0)\ne\epsilon$, no grain is ever lost, and the evolution of $h_t$ does not depend on the leak path.
\end{enumerate}
\end{theorem}
\begin{proof}
Lemma~\ref{lem:parity} applies. By \eqref{eq:leakcolour}, in case (1) the leak is always on an active cell and in case (2) always on an inactive one, which proves (2). In case (1), suppose a reachable closed recurrent class contains a non-stable pile. By the proof of Theorem~\ref{thm:general}, no perimeter cell in that class fires at a time when the leak has its colour. These are exactly its active times, so no perimeter cell fires at all, contradicting Lemma~\ref{lem:allfire}. Finally, absorption times of finite Markov chains that are almost surely absorbed have finite mean.
\end{proof}

\begin{theorem}\label{thm:reset}
Let every height be $3$ and add grains on a nonempty set $S$ of cells of colour $\epsilon$, between $1$ and $d(v)$ grains at each $v\in S$. If $\kappa(\ell_0)\ne\epsilon$, then every cell $v$ fires exactly at the times $k,k+2,k+4,\dots$, where $k=\dist(v,S)$. In particular the pile has period $2$ from time $\max_v\dist(v,S)$ on.

Consequently $\Prob(T<\infty)$ equals $1$ if $\kappa(\ell_0)=\epsilon$ and $0$ otherwise. For a uniformly random initial leak, $\Prob(T<\infty)=\tfrac12$, for every board and every such $S$.
\end{theorem}
\begin{proof}
Assume $\kappa(\ell_0)\ne\epsilon$. No grain is lost by Theorem~\ref{thm:onecolour}. Since $S$ has a single colour, $k\equiv\kappa(v)+\epsilon\pmod2$, so the distances of adjacent cells to $S$ differ by exactly $1$. We prove the firing rule by induction on time. At $t=0$ precisely the cells of $S$ fire. For $0<t<k$ no neighbour of $v$ has fired before $t$ by induction, since each has distance at least $k-1$ from $S$. Thus $v$ still has height three. At $t=k>0$ at least one neighbour at distance $k-1$ has just fired, so $v$ fires. The parity lemma rules out firing at $k+1$ and at all later times of that parity.

Now take $t\ge k+2$ with $t\equiv k\pmod2$. By induction $v$ fired at $t-2$, and all its neighbours fired at $t-1$ since their distances are $k\pm1$. Thus $h_t(v)=h_{t-2}(v)$, and $v$ fires again. Once every cell has fired, every pair of successive rounds restores all heights. The firing sets alternate between the two colours, so the period is exactly two.

For $\kappa(\ell_0)=\epsilon$, stabilization follows from Theorem~\ref{thm:onecolour}. The two colours occur equally often on the perimeter.
\end{proof}

\begin{example}[Two grains suffice for a longer period]\label{ex:two}
On the $3\times3$ board, start with three grains per cell. Add one grain at $(1,1)$ and one at $(2,3)$, cells of opposite colours, and let the leak follow $(1,1),(2,1),(1,1),(1,2)$. The first three updates give
\[
\begin{matrix}4&3&3\\3&3&4\\3&3&3\end{matrix}\;\to\;
\begin{matrix}1&4&4\\4&4&1\\3&3&4\end{matrix}\;\to\;
\begin{matrix}3&3&3\\1&2&4\\4&5&2\end{matrix}\;\to\;
\begin{matrix}3&3&4\\2&4&1\\3&3&4\end{matrix}\,.
\]
Two grains are lost, the minimum allowed by Proposition~\ref{prop:mass}. The last pile lies on a lossless cycle of period $6$, and from then on the leak is never on a firing cell. Starting from $\ell_0=(1,1)$, this path has probability $1/8$.
\end{example}

Table~\ref{tab:two} gives the outcome probabilities for two added grains on the $3\times3$ board with a uniformly random initial leak. We compute them from the finite Markov chain as described in Appendix~\ref{sec:computations}. For each opposite-colour pair in the table a period greater than two has positive probability. The general question remains open.

\begin{table}[ht]\centering
\begin{tabular}{lccccc}\toprule
Added at & stable & period 2 & period 4 & period 6 & period 8\\\midrule
same colour (possibly one cell) & 0.5 & 0.5 & 0 & 0 & 0\\
corner and adjacent side cell & 0.0856 & 0.8027 & 0.0061 & 0.0801 & 0.0254\\
corner and distant side cell & 0 & 0.5711 & 0.1030 & 0.3259 & 0\\
centre and side cell & 0.0567 & 0.8281 & 0.0683 & 0.00004145 & 0.0469\\\bottomrule
\end{tabular}
\caption{Two grains added to the all-$3$ pile, $n=3$, uniform initial leak. Positive entries are rounded. Zeros are exact.}\label{tab:two}
\end{table}

The smallest positive entry would disappear at four decimal places. To see why it is positive, add the grains at $(1,2)$ and $(2,2)$, number the perimeter clockwise from $0$ at $(1,1)$, and take the leak positions
\[
 4,5,6,7,0,1,2,3,4,5,4,3,2,3,4,3,2,1,0,1,2,3,4.
\]
After $22$ updates the rows are $(3,3,3)$, $(1,3,2)$ and $(3,4,2)$. The leak is at position $4$. Iterating \eqref{eq:update} gives a leak-safe cycle of period six from that point.

\section{Cycles in which every cell fires once}

\begin{proposition}\label{prop:onewave}
Let $p\ge3$. The board has a lossless cycle of period $p$ in which every cell fires exactly once per period if and only if the grid graph has a cycle whose length is divisible by $p$.
\end{proposition}
\begin{proof}
Suppose first that such a lossless cycle exists, and let $\varphi(v)\in\Z/p$ be the firing time of $v$. Since $v$ does not fire at time $\varphi(v)-1$ but fires at time $\varphi(v)$, some neighbour fires at time $\varphi(v)-1$. Choose one and call it $\pi(v)$. Iterating $\pi$ eventually reaches a cycle of distinct cells. Since each step decreases the firing time by one modulo $p$, its length $L$ is divisible by $p$. As $p\ge3$, also $L\ge3$, so this is a cycle of the grid graph.

Conversely (compare \cite[Prop.~6.8]{Prisner}), let $x_0,x_1,\dots,x_{kp-1}$ be a cycle in the grid graph and put $\varphi(x_i)=i\bmod p$. Working outwards, give each remaining cell the value $\varphi(u)+1$ for some neighbour $u$ that already has one. Represent the values by $0,\dots,p-1$. Every cell $v$ now has a neighbour of phase $\varphi(v)-1$ modulo $p$. Let
\[
h_0(v)=4-\#\{u\sim v:\varphi(u)<\varphi(v)\}.
\]
We prove by induction on $t$ that $v$ fires exactly when $t\equiv\varphi(v)\pmod p$, always at height $4$. Up to time $\varphi(v)$ the initial deficit from $4$ is filled by precisely the neighbours of smaller phase. If $\varphi(v)>0$, at least one of them fires in round $\varphi(v)-1$, so $v$ cannot fire sooner. After a firing at time $s$, the cell sends $d(v)$ grains and receives one from each neighbour during rounds $s,\ldots,s+p-1$. At least one arrives in the last round, from a neighbour of phase $\varphi(v)-1$ modulo $p$. Hence the height remains below $4$ until time $s+p$, when it returns to $4$. This proves the induction and gives a return of all heights after $p$ rounds. A shorter period is impossible since each cell fires just once.
\end{proof}

\begin{theorem}\label{thm:alleven}
Every even integer $p$ with $2\le p\le n^2$ is the period of a leak-safe cycle on the $n\times n$ board.
\end{theorem}
\begin{proof}
For $p=2$ use the final cycle in Theorem~\ref{thm:reset}. Let $p\ge4$. We construct a cycle of length $p$ in the grid graph. Start with the $4$-cycle around a unit square in the top left corner. If a unit square shares exactly one edge with the current cycle and its other two vertices are unused, replacing that edge by the other three edges of the square lengthens the cycle by $2$. First extend to the right along rows $1$ and $2$. Then extend downwards in the column pairs $\{1,2\},\{3,4\},\dots$, one square at a time. If $n$ is even, this ends with all $n^2$ cells. If $n$ is odd, attach further squares between columns $n-1$ and $n$ at each row pair $\{r,r+1\}$ with $r$ odd and $3\le r\le n-2$. This leaves only $(n,n)$ unused. All even lengths from $4$ on occur along the way.

Apply Proposition~\ref{prop:onewave}. Since $p$ is even and $\varphi$ increases by $1$ along the cycle and in each outward step, $\varphi(v)-\kappa(v)$ is constant modulo $2$. Hence the lossless cycle is leak-safe.
\end{proof}

For example, on the $2\times2$ board
\[
\begin{matrix}4&3\\2&3\end{matrix}\;\to\;\begin{matrix}2&4\\3&3\end{matrix}\;\to\;\begin{matrix}3&2\\3&4\end{matrix}\;\to\;\begin{matrix}3&3\\4&2\end{matrix}\;\to\;\begin{matrix}4&3\\2&3\end{matrix}
\]
has period $4$. Exhaustive enumeration gives exactly $\{2,4\}$ for the periods of non-stable leak-safe cycles when $n=2$ and $\{2,4,6,8\}$ when $n=3$ (Appendix~\ref{sec:computations}).

\section{Token piles and the non-interference lemma}\label{sec:token}

\begin{definition}\label{def:token}
Put one token on each edge of the grid graph, pointing at one of its two ends. The associated \emph{token pile} is
\[
h(v)=4-d(v)+\#\{\text{tokens pointing at }v\}.
\]
\end{definition}
A cell of a token pile fires if and only if all its tokens point at it. Adjacent cells cannot fire together. Firing $v$ turns all tokens at $v$ around, and the result is again a token pile. Thus lossless dynamics on token piles is edge reversal, in which all sinks of an orientation are reversed simultaneously. Subtracting $4-d(v)$ at each cell gives the corresponding ordinary parallel chip-firing game with $|E|$ chips.

\begin{remark}\label{rem:minmass}
The token piles account for all non-stable lossless cycles at the minimum possible mass $4mn-|E|$ (compare \cite{GolesPrisner}). Indeed, for each cell take its last firing strictly before the current time. On every edge the earlier firing end has received a grain from the later one since it fired, in addition to the $4-d(v)$ it retained. A tie contributes to both ends. Summing gives at least $4mn-2|E|+|E|$ grains. Equality rules out ties and gives exactly the token pile obtained by pointing each edge towards the earlier end. Together with Proposition~\ref{prop:mass}, this confines leak-safe periods greater than two to the mass interval $[4mn-|E|,3mn]$.
\end{remark}

\begin{definition}
Let $G$ be a finite connected simple graph. A \emph{schedule} on $G$ assigns to each vertex $v$ a set $F(v)\subset\Z$, unbounded in both directions, such that for adjacent $u,v$ the sets $F(u),F(v)$ are disjoint and \emph{alternate}. Between two consecutive elements of one there is exactly one element of the other. The \emph{orientation of the schedule} points each edge $uv$ at the end with the smaller first scheduled time in $[0,\infty)$. A vertex \emph{fires} when it is reversed as a sink. On the grid, placing one token on each edge according to this orientation gives the \emph{token pile of the schedule}, and the two notions of firing agree.
\end{definition}

The next lemma is a variant of the independence of critical cycles \cite[Lemma~7]{MMZ}. See also claim~(1) in \cite{Kiwi}. Our version prescribes the firing times explicitly, holds from time $0$ on, and replaces the comparison with all other cycles of the graph by a local condition on the schedule.

\begin{lemma}[Non-interference]\label{lem:noninterference}
Let $F$ be a schedule on $G$ and let $x_0,\dots,x_{L-1}$ be a cycle in $G$ (indices modulo $L$) with $F(x_{i+1})=F(x_i)+1$ for all $i$. Under edge reversal started from the orientation of $F$, each $x_i$ fires exactly at the times in $F(x_i)\cap[0,\infty)$. On the grid this is the lossless evolution of the token pile of $F$.
\end{lemma}
\begin{proof}
Let $s_k(v)$ be the $k$th element of $F(v)\cap[0,\infty)$ and $\tau_k(v)$ the time of the $k$th actual firing of $v$, for $k\ge1$.

\emph{No vertex fires late.} We first show that $\tau_k(v)\le s_k(v)$ for every vertex $v$. We use induction on $s_k(v)$. For its $k$th firing, $v$ needs its own first $k-1$ firings and, from each neighbour $u$, the first $k-1$ firings if the edge $uv$ initially points at $v$, and the first $k$ if it points at $u$. By alternation all of these are scheduled before $s_k(v)$, so by induction they have happened before $s_k(v)$. Hence $v$ fires for the $k$th time at $s_k(v)$ at the latest.

\emph{No vertex of the specified cycle fires early.} We now show that $\tau_k(x_i)\ge s_k(x_i)$. Again we use induction on $s_k(x_i)$. Put $v=x_i$ and $u=x_{i-1}$. If $0\in F(v)$, then $s_1(v)=0$, and for $k\ge2$ we have $s_k(v)=s_{k-1}(u)+1$, while $v$ must wait for the $(k-1)$st firing of $u$. So $\tau_k(v)\ge\tau_{k-1}(u)+1\ge s_k(v)$. If $0\notin F(v)$, then $s_k(v)=s_k(u)+1$, the edge $uv$ initially points at $u$, and $\tau_k(v)\ge\tau_k(u)+1\ge s_k(v)$.
\end{proof}

\begin{definition}
A \emph{circuit} is an induced cycle of the grid graph of length $6k$ with $k\ge2$. Number the cells of each circuit consecutively modulo its length, choosing direction and origin so the number $i(v)$ has parity $\kappa(v)$. A family is \emph{admissible} if its circuits are vertex-disjoint and the numbering can be chosen so that
\begin{enumerate}
\item adjacent cells on different circuits have numbers differing by three modulo six,
\item at each cell off the circuits the numbers of its circuit neighbours occupy at most two residues modulo six.
\end{enumerate}
In particular the second condition holds when there are at most two circuit neighbours.
\end{definition}

\begin{proposition}\label{prop:family}
Let $C_1,\dots,C_s$ be an admissible family of circuits of lengths $6k_1,\dots,6k_s$. There is a token pile whose lossless evolution enters a leak-safe cycle with period exactly $6\lcm(k_1,\dots,k_s)$.
\end{proposition}
\begin{proof}
\emph{Circuit cells.} Use an admissible numbering. For the cell with number $i$ let
\begin{equation}\label{eq:F}
F(v)=\{\,i+6j+2\cdot\mathbf 1_{\{k\mid j\}} : j\in\Z\,\}.
\end{equation}
Changing the representative of $i$ by $6k$ leaves this set unchanged, and $F(x_{i+1})=F(x_i)+1$. Thus $k$ waves run around the circuit, one of them delayed by two rounds. (A displacement by $1$, as in \cite{Kiwi}, would violate the parity needed for leak-safety.) The gaps of $F(v)$ are $6$, except for one gap $8$ and one gap $4$ in each block of $6k$. So $F(v)$ has minimal period exactly $6k$. Consecutive cells of a circuit alternate because all gaps exceed $1$. Across an edge between circuits the possible times lie in alternating windows $[i+6j,i+6j+2]$ and $[i+6j+3,i+6j+5]$, each containing one event of its respective cell.

\emph{Other cells.} For $v$ on no circuit let $F(v)=\varphi(v)+6\Z$ with $\varphi(v)\equiv\kappa(v)\pmod2$, which leaves three residues modulo $6$. For each circuit neighbour with number $i$, exclude $\varphi(v)\equiv i+1\pmod6$. At most two residues are excluded, so at least one remains. Then $\varphi(v)$ is congruent to $i+3$ or $i+5$ modulo six. In the first case the interval $(i+6j-3,\,i+6j+3)$, and in the second the interval $(i+6j-1,\,i+6j+5)$, lies between consecutive elements of $F(v)$ and contains exactly one element of the neighbour's set, namely $i+6j$ or $i+6j+2$. So the two sets alternate. Adjacent cells on no circuit have distinct residues modulo $6$ and alternate. Thus $F$ is a schedule, and $F(v)\subset\kappa(v)+2\Z$ for all $v$.

\emph{Periods.} By Lemma~\ref{lem:noninterference} each circuit cell fires exactly on schedule from time $0$ on. So the eventual period is a multiple of every $6k_i$. The reverse divisibility follows from Corollary~\ref{cor:schedule} below since the entire schedule repeats after $6\lcm(k_1,\ldots,k_s)$ rounds.

\emph{Leak-safety.} Some cells with $\kappa(v)=1$ may be ready to fire at time $0$. None is on any critical cycle. Indeed the proof of Corollary~\ref{cor:schedule} shows that all critical cycles follow the schedule from time zero, and no odd cell is scheduled at zero. Fire all ready odd cells once at time $-1$. These legal preliminary reversals preserve both period arguments above. Now only cells of colour $0$ are ready at time $0$. The parity lemma (Lemma~\ref{lem:parity}) applies with $\epsilon=0$ since token heights are at most four. Thus all firings at time $t$ are at cells of colour $t\bmod 2$, and a leak starting on colour one can never remove a grain.
\end{proof}

\section{Long periods}\label{sec:long}

Recall that $\lcm(1,\dots,K)\ge2^{K-1}$. It equals the least common multiple of the numbers $q_p(K)$, the largest power of $p$ not exceeding $K$, over all primes $p\le K$.

\begin{theorem}[Straight strips]\label{thm:strips}
Let $n\ge43$ and $K=\lfloor(n+2)/3\rfloor$. The $n\times n$ board has a leak-safe cycle of period at least $6\lcm(1,\dots,K)\ge6\cdot2^{K-1}$.
\end{theorem}
\begin{proof}
For $k\ge2$ the boundary cells of a $4\times(3k-2)$ rectangle form an induced cycle of length $2\cdot4+2(3k-2)-4=6k$. Place one such rectangle for each $k=q_p(K)$, $p\le K$ prime, left-aligned, in rows $5i+1,\dots,5i+4$ for $i=0,1,\dots$. The width is $3k-2\le n$. The number of primes up to $K$ is at most $(K+1)/2\le(n+5)/6$, and there is room for $\lfloor(n+1)/5\rfloor\ge(n-3)/5$ rectangles, which suffices for $n\ge43$.

The family is admissible. A cell inside a rectangle has at most two circuit neighbours because the inner part is $2\times(3k-4)$ with $3k-4\ge2$. A cell in an empty row has circuit neighbours only above and below. A cell to the right of a rectangle has at most one. Apply Proposition~\ref{prop:family}.
\end{proof}

\begin{theorem}[Snake]\label{thm:snake}
For every $0<c<1/3$ and all sufficiently large $n$, the $n\times n$ board has a leak-safe token cycle of period at least $\exp(c\,n\sqrt{\log n})$.
\end{theorem}
\begin{proof}
\emph{The corridor.} Let $J=\lfloor(n+2)/6\rfloor$. Leg $j$ ($0\le j<J$) occupies rows $6j+1,\dots,6j+4$ and columns $5,\dots,n-4$. Consecutive legs $j,j+1$ are joined by a \emph{turn}, a block of $10$ rows ($6j+1,\dots,6j+10$) and $4$ columns, at the right side for even $j$ and at the left side for odd $j$. This gives a corridor of width $4$ with $M=J(n-8)$ \emph{straight columns} (vertical $4$-cell slices of the legs), which we number $1,\dots,M$ along the corridor. Two rows separate consecutive legs.

\emph{Segments.} For $a<b$ let $R(a,b)$ be the part of the corridor from straight column $a$ to straight column $b$, including the $\tau$ turns between them. If $\tau\geq 1$ or $b-a\ge3$, the cells of $R(a,b)$ that touch its complement in the infinite grid, even at a corner, form an induced cycle of length
\begin{equation}\label{eq:length}
\lambda(a,b)=2(b-a+1)+4+20\tau .
\end{equation}
Indeed each straight column contributes its top and bottom cell, the two end columns contribute two further cells each, and a turn contributes $4+8+4$ cells on its outer side and $4$ on its inner side.

\emph{Placement.} Let $n>30$. Given a straight column $a_0$ and $k\ge2$, we claim that there are $a\in[a_0,a_0+20]$ and $b\le a+3k-3$ with $\lambda(a,b)=6k$, provided at least $3k+21$ straight columns remain, counting $a_0$. Use the right side of \eqref{eq:length} as a numerical cost even for short segments. Take $b\ge a_0$ maximal with $\lambda(a_0,b)\le6k$. If equality fails, then $b$ and $b+1$ are separated by a turn, and $\lambda(a_0,b)=6k-2s$ with $1\le s\le10$, because the next value is larger by $22$. If no turn lies between $a_0$ and $a_0+e$, where $e=11-s\in[1,10]$, then $\lambda(a_0+e,b+1)=6k-2s+22-2e=6k$. If there is such a turn, replace $a_0$ by the first straight column after it, a shift of at most $10$, and repeat the argument. Each leg has more than $10$ columns, so the exceptional case cannot recur at the start of a leg. By \eqref{eq:length}, $b-a+1\le3k-2$.

Place segments one after another, leaving at least one straight column free between consecutive ones. Counting the initial shift and one free column at the end, we use at most $20+(3k-2)+1\le 3k+21$ straight columns per segment.

\emph{Admissibility.} Inside a segment, the cells off the circuit form a corridor of width $2$, and each has at most two circuit neighbours. This includes the cells at the ends and in the turns. Cells in the two free rows between legs have a circuit neighbour on one side only, except next to the inner side of a turn, where they have two. Cells of a free straight column have circuit neighbours at most to the left and right. All remaining cells have at most two circuit neighbours.

\emph{Counting.} Let $0<c<1/3$, let $K=\lfloor c'n\sqrt{\log n}\rfloor$ with $c<c'<1/3$, and use the segments with $k=q_p(K)$ for all primes $p\le K$. They need at most $\sum_{p\le K}(3q_p(K)+21)$ straight columns. Only the $O(\sqrt K)$ primes $p\le\sqrt K$ have $q_p(K)\ne p$, so by the prime number theorem the sum is
\[
(1+o(1))\,\frac{3K^2}{2\log K}=\Bigl(\frac{3c'^2}2+o(1)\Bigr)n^2,
\]
because $\log K\sim\log n$. This is less than $M=(\tfrac16+o(1))n^2$ for large $n$. By Proposition~\ref{prop:family} the period is at least $6\lcm(1,\dots,K)=e^{(1+o(1))K}\ge\exp(c\,n\sqrt{\log n})$.
\end{proof}

\begin{remark}
Table~\ref{tab:sim} lists measured periods, all equal to $6\lcm(k_1,\ldots,k_s)$ as predicted. Figure~\ref{fig:thirteen} gives an example of period $360$ on $169$ cells.
\end{remark}

\begin{table}[ht]\centering
\begin{tabular}{rrr@{\qquad\qquad}rrr}\toprule
\multicolumn{3}{c}{straight strips}&\multicolumn{3}{c}{snake}\\
$n$&$K$&period&$n$&$K$&period\\\midrule
14&5&360&20&4&72\\
20&7&2\,520&26&10&15\,120\\
25&9&15\,120&32&12&166\,320\\
34&12&166\,320&38&16&4\,324\,320\\
43&15&2\,162\,160&&&\\\bottomrule
\end{tabular}
\caption{Measured periods of the constructed piles. For the snake, $K$ is the largest value for which greedy placement succeeded, taking the prime powers in decreasing order and starting each segment as early as possible.}\label{tab:sim}
\end{table}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.56,font=\small]
\filldraw[fill=cA,draw=black!30] (0,-1) rectangle ++(1,1); \node at (0.5,-0.5) {3};
\filldraw[fill=cA,draw=black!30] (1,-1) rectangle ++(1,1); \node at (1.5,-0.5) {3};
\filldraw[fill=cA,draw=black!30] (2,-1) rectangle ++(1,1); \node at (2.5,-0.5) {2};
\filldraw[fill=cA,draw=black!30] (3,-1) rectangle ++(1,1); \node at (3.5,-0.5) {3};
\filldraw[fill=cA,draw=black!30] (4,-1) rectangle ++(1,1); \node at (4.5,-0.5) {1};
\filldraw[fill=cA,draw=black!30] (5,-1) rectangle ++(1,1); \node at (5.5,-0.5) {\bfseries 4};
\filldraw[fill=cA,draw=black!30] (6,-1) rectangle ++(1,1); \node at (6.5,-0.5) {3};
\filldraw[fill=cA,draw=black!30] (7,-1) rectangle ++(1,1); \node at (7.5,-0.5) {3};
\filldraw[fill=cA,draw=black!30] (8,-1) rectangle ++(1,1); \node at (8.5,-0.5) {3};
\filldraw[fill=cA,draw=black!30] (9,-1) rectangle ++(1,1); \node at (9.5,-0.5) {3};
\filldraw[fill=cA,draw=black!30] (10,-1) rectangle ++(1,1); \node at (10.5,-0.5) {1};
\filldraw[fill=cA,draw=black!30] (11,-1) rectangle ++(1,1); \node at (11.5,-0.5) {\bfseries 4};
\filldraw[fill=cA,draw=black!30] (12,-1) rectangle ++(1,1); \node at (12.5,-0.5) {3};
\filldraw[fill=cA,draw=black!30] (0,-2) rectangle ++(1,1); \node at (0.5,-1.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (1,-2) rectangle ++(1,1); \node at (1.5,-1.5) {0};
\filldraw[fill=white,draw=black!30] (2,-2) rectangle ++(1,1); \node at (2.5,-1.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (3,-2) rectangle ++(1,1); \node at (3.5,-1.5) {0};
\filldraw[fill=white,draw=black!30] (4,-2) rectangle ++(1,1); \node at (4.5,-1.5) {2};
\filldraw[fill=white,draw=black!30] (5,-2) rectangle ++(1,1); \node at (5.5,-1.5) {2};
\filldraw[fill=white,draw=black!30] (6,-2) rectangle ++(1,1); \node at (6.5,-1.5) {1};
\filldraw[fill=white,draw=black!30] (7,-2) rectangle ++(1,1); \node at (7.5,-1.5) {3};
\filldraw[fill=white,draw=black!30] (8,-2) rectangle ++(1,1); \node at (8.5,-1.5) {2};
\filldraw[fill=white,draw=black!30] (9,-2) rectangle ++(1,1); \node at (9.5,-1.5) {0};
\filldraw[fill=white,draw=black!30] (10,-2) rectangle ++(1,1); \node at (10.5,-1.5) {3};
\filldraw[fill=white,draw=black!30] (11,-2) rectangle ++(1,1); \node at (11.5,-1.5) {0};
\filldraw[fill=cA,draw=black!30] (12,-2) rectangle ++(1,1); \node at (12.5,-1.5) {3};
\filldraw[fill=cA,draw=black!30] (0,-3) rectangle ++(1,1); \node at (0.5,-2.5) {1};
\filldraw[fill=white,draw=black!30] (1,-3) rectangle ++(1,1); \node at (1.5,-2.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (2,-3) rectangle ++(1,1); \node at (2.5,-2.5) {0};
\filldraw[fill=white,draw=black!30] (3,-3) rectangle ++(1,1); \node at (3.5,-2.5) {2};
\filldraw[fill=white,draw=black!30] (4,-3) rectangle ++(1,1); \node at (4.5,-2.5) {2};
\filldraw[fill=white,draw=black!30] (5,-3) rectangle ++(1,1); \node at (5.5,-2.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (6,-3) rectangle ++(1,1); \node at (6.5,-2.5) {0};
\filldraw[fill=white,draw=black!30] (7,-3) rectangle ++(1,1); \node at (7.5,-2.5) {2};
\filldraw[fill=white,draw=black!30] (8,-3) rectangle ++(1,1); \node at (8.5,-2.5) {0};
\filldraw[fill=white,draw=black!30] (9,-3) rectangle ++(1,1); \node at (9.5,-2.5) {2};
\filldraw[fill=white,draw=black!30] (10,-3) rectangle ++(1,1); \node at (10.5,-2.5) {2};
\filldraw[fill=white,draw=black!30] (11,-3) rectangle ++(1,1); \node at (11.5,-2.5) {3};
\filldraw[fill=cA,draw=black!30] (12,-3) rectangle ++(1,1); \node at (12.5,-2.5) {1};
\filldraw[fill=cA,draw=black!30] (0,-4) rectangle ++(1,1); \node at (0.5,-3.5) {2};
\filldraw[fill=cA,draw=black!30] (1,-4) rectangle ++(1,1); \node at (1.5,-3.5) {1};
\filldraw[fill=cA,draw=black!30] (2,-4) rectangle ++(1,1); \node at (2.5,-3.5) {2};
\filldraw[fill=cA,draw=black!30] (3,-4) rectangle ++(1,1); \node at (3.5,-3.5) {2};
\filldraw[fill=cA,draw=black!30] (4,-4) rectangle ++(1,1); \node at (4.5,-3.5) {\bfseries 4};
\filldraw[fill=cA,draw=black!30] (5,-4) rectangle ++(1,1); \node at (5.5,-3.5) {0};
\filldraw[fill=cA,draw=black!30] (6,-4) rectangle ++(1,1); \node at (6.5,-3.5) {2};
\filldraw[fill=cA,draw=black!30] (7,-4) rectangle ++(1,1); \node at (7.5,-3.5) {3};
\filldraw[fill=cA,draw=black!30] (8,-4) rectangle ++(1,1); \node at (8.5,-3.5) {3};
\filldraw[fill=cA,draw=black!30] (9,-4) rectangle ++(1,1); \node at (9.5,-3.5) {3};
\filldraw[fill=cA,draw=black!30] (10,-4) rectangle ++(1,1); \node at (10.5,-3.5) {3};
\filldraw[fill=cA,draw=black!30] (11,-4) rectangle ++(1,1); \node at (11.5,-3.5) {3};
\filldraw[fill=cA,draw=black!30] (12,-4) rectangle ++(1,1); \node at (12.5,-3.5) {\bfseries 4};
\filldraw[fill=cB,draw=black!30] (0,-5) rectangle ++(1,1); \node at (0.5,-4.5) {3};
\filldraw[fill=cB,draw=black!30] (1,-5) rectangle ++(1,1); \node at (1.5,-4.5) {3};
\filldraw[fill=cB,draw=black!30] (2,-5) rectangle ++(1,1); \node at (2.5,-4.5) {3};
\filldraw[fill=cB,draw=black!30] (3,-5) rectangle ++(1,1); \node at (3.5,-4.5) {\bfseries 4};
\filldraw[fill=cB,draw=black!30] (4,-5) rectangle ++(1,1); \node at (4.5,-4.5) {0};
\filldraw[fill=cB,draw=black!30] (5,-5) rectangle ++(1,1); \node at (5.5,-4.5) {3};
\filldraw[fill=cB,draw=black!30] (6,-5) rectangle ++(1,1); \node at (6.5,-4.5) {3};
\filldraw[fill=white,draw=black!30] (7,-5) rectangle ++(1,1); \node at (7.5,-4.5) {0};
\filldraw[fill=white,draw=black!30] (8,-5) rectangle ++(1,1); \node at (8.5,-4.5) {2};
\filldraw[fill=white,draw=black!30] (9,-5) rectangle ++(1,1); \node at (9.5,-4.5) {2};
\filldraw[fill=white,draw=black!30] (10,-5) rectangle ++(1,1); \node at (10.5,-4.5) {2};
\filldraw[fill=white,draw=black!30] (11,-5) rectangle ++(1,1); \node at (11.5,-4.5) {2};
\filldraw[fill=white,draw=black!30] (12,-5) rectangle ++(1,1); \node at (12.5,-4.5) {3};
\filldraw[fill=cB,draw=black!30] (0,-6) rectangle ++(1,1); \node at (0.5,-5.5) {3};
\filldraw[fill=white,draw=black!30] (1,-6) rectangle ++(1,1); \node at (1.5,-5.5) {0};
\filldraw[fill=white,draw=black!30] (2,-6) rectangle ++(1,1); \node at (2.5,-5.5) {1};
\filldraw[fill=white,draw=black!30] (3,-6) rectangle ++(1,1); \node at (3.5,-5.5) {2};
\filldraw[fill=white,draw=black!30] (4,-6) rectangle ++(1,1); \node at (4.5,-5.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (5,-6) rectangle ++(1,1); \node at (5.5,-5.5) {0};
\filldraw[fill=cB,draw=black!30] (6,-6) rectangle ++(1,1); \node at (6.5,-5.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (7,-6) rectangle ++(1,1); \node at (7.5,-5.5) {2};
\filldraw[fill=white,draw=black!30] (8,-6) rectangle ++(1,1); \node at (8.5,-5.5) {0};
\filldraw[fill=white,draw=black!30] (9,-6) rectangle ++(1,1); \node at (9.5,-5.5) {2};
\filldraw[fill=white,draw=black!30] (10,-6) rectangle ++(1,1); \node at (10.5,-5.5) {2};
\filldraw[fill=white,draw=black!30] (11,-6) rectangle ++(1,1); \node at (11.5,-5.5) {2};
\filldraw[fill=white,draw=black!30] (12,-6) rectangle ++(1,1); \node at (12.5,-5.5) {3};
\filldraw[fill=cB,draw=black!30] (0,-7) rectangle ++(1,1); \node at (0.5,-6.5) {2};
\filldraw[fill=white,draw=black!30] (1,-7) rectangle ++(1,1); \node at (1.5,-6.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (2,-7) rectangle ++(1,1); \node at (2.5,-6.5) {2};
\filldraw[fill=white,draw=black!30] (3,-7) rectangle ++(1,1); \node at (3.5,-6.5) {0};
\filldraw[fill=white,draw=black!30] (4,-7) rectangle ++(1,1); \node at (4.5,-6.5) {3};
\filldraw[fill=white,draw=black!30] (5,-7) rectangle ++(1,1); \node at (5.5,-6.5) {3};
\filldraw[fill=cB,draw=black!30] (6,-7) rectangle ++(1,1); \node at (6.5,-6.5) {0};
\filldraw[fill=white,draw=black!30] (7,-7) rectangle ++(1,1); \node at (7.5,-6.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (8,-7) rectangle ++(1,1); \node at (8.5,-6.5) {2};
\filldraw[fill=white,draw=black!30] (9,-7) rectangle ++(1,1); \node at (9.5,-6.5) {0};
\filldraw[fill=white,draw=black!30] (10,-7) rectangle ++(1,1); \node at (10.5,-6.5) {2};
\filldraw[fill=white,draw=black!30] (11,-7) rectangle ++(1,1); \node at (11.5,-6.5) {2};
\filldraw[fill=white,draw=black!30] (12,-7) rectangle ++(1,1); \node at (12.5,-6.5) {3};
\filldraw[fill=cB,draw=black!30] (0,-8) rectangle ++(1,1); \node at (0.5,-7.5) {2};
\filldraw[fill=cB,draw=black!30] (1,-8) rectangle ++(1,1); \node at (1.5,-7.5) {0};
\filldraw[fill=cB,draw=black!30] (2,-8) rectangle ++(1,1); \node at (2.5,-7.5) {\bfseries 4};
\filldraw[fill=cB,draw=black!30] (3,-8) rectangle ++(1,1); \node at (3.5,-7.5) {3};
\filldraw[fill=cB,draw=black!30] (4,-8) rectangle ++(1,1); \node at (4.5,-7.5) {2};
\filldraw[fill=cB,draw=black!30] (5,-8) rectangle ++(1,1); \node at (5.5,-7.5) {1};
\filldraw[fill=cB,draw=black!30] (6,-8) rectangle ++(1,1); \node at (6.5,-7.5) {2};
\filldraw[fill=white,draw=black!30] (7,-8) rectangle ++(1,1); \node at (7.5,-7.5) {0};
\filldraw[fill=white,draw=black!30] (8,-8) rectangle ++(1,1); \node at (8.5,-7.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (9,-8) rectangle ++(1,1); \node at (9.5,-7.5) {3};
\filldraw[fill=white,draw=black!30] (10,-8) rectangle ++(1,1); \node at (10.5,-7.5) {1};
\filldraw[fill=white,draw=black!30] (11,-8) rectangle ++(1,1); \node at (11.5,-7.5) {2};
\filldraw[fill=white,draw=black!30] (12,-8) rectangle ++(1,1); \node at (12.5,-7.5) {3};
\filldraw[fill=cC,draw=black!30] (0,-9) rectangle ++(1,1); \node at (0.5,-8.5) {3};
\filldraw[fill=cC,draw=black!30] (1,-9) rectangle ++(1,1); \node at (1.5,-8.5) {3};
\filldraw[fill=cC,draw=black!30] (2,-9) rectangle ++(1,1); \node at (2.5,-8.5) {1};
\filldraw[fill=cC,draw=black!30] (3,-9) rectangle ++(1,1); \node at (3.5,-8.5) {1};
\filldraw[fill=cC,draw=black!30] (4,-9) rectangle ++(1,1); \node at (4.5,-8.5) {0};
\filldraw[fill=cC,draw=black!30] (5,-9) rectangle ++(1,1); \node at (5.5,-8.5) {\bfseries 4};
\filldraw[fill=cC,draw=black!30] (6,-9) rectangle ++(1,1); \node at (6.5,-8.5) {3};
\filldraw[fill=cC,draw=black!30] (7,-9) rectangle ++(1,1); \node at (7.5,-8.5) {3};
\filldraw[fill=cC,draw=black!30] (8,-9) rectangle ++(1,1); \node at (8.5,-8.5) {1};
\filldraw[fill=cC,draw=black!30] (9,-9) rectangle ++(1,1); \node at (9.5,-8.5) {2};
\filldraw[fill=white,draw=black!30] (10,-9) rectangle ++(1,1); \node at (10.5,-8.5) {0};
\filldraw[fill=white,draw=black!30] (11,-9) rectangle ++(1,1); \node at (11.5,-8.5) {2};
\filldraw[fill=white,draw=black!30] (12,-9) rectangle ++(1,1); \node at (12.5,-8.5) {3};
\filldraw[fill=cC,draw=black!30] (0,-10) rectangle ++(1,1); \node at (0.5,-9.5) {3};
\filldraw[fill=white,draw=black!30] (1,-10) rectangle ++(1,1); \node at (1.5,-9.5) {0};
\filldraw[fill=white,draw=black!30] (2,-10) rectangle ++(1,1); \node at (2.5,-9.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (3,-10) rectangle ++(1,1); \node at (3.5,-9.5) {3};
\filldraw[fill=white,draw=black!30] (4,-10) rectangle ++(1,1); \node at (4.5,-9.5) {3};
\filldraw[fill=white,draw=black!30] (5,-10) rectangle ++(1,1); \node at (5.5,-9.5) {1};
\filldraw[fill=white,draw=black!30] (6,-10) rectangle ++(1,1); \node at (6.5,-9.5) {1};
\filldraw[fill=white,draw=black!30] (7,-10) rectangle ++(1,1); \node at (7.5,-9.5) {0};
\filldraw[fill=white,draw=black!30] (8,-10) rectangle ++(1,1); \node at (8.5,-9.5) {\bfseries 4};
\filldraw[fill=cC,draw=black!30] (9,-10) rectangle ++(1,1); \node at (9.5,-9.5) {0};
\filldraw[fill=white,draw=black!30] (10,-10) rectangle ++(1,1); \node at (10.5,-9.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (11,-10) rectangle ++(1,1); \node at (11.5,-9.5) {0};
\filldraw[fill=white,draw=black!30] (12,-10) rectangle ++(1,1); \node at (12.5,-9.5) {3};
\filldraw[fill=cC,draw=black!30] (0,-11) rectangle ++(1,1); \node at (0.5,-10.5) {3};
\filldraw[fill=white,draw=black!30] (1,-11) rectangle ++(1,1); \node at (1.5,-10.5) {3};
\filldraw[fill=white,draw=black!30] (2,-11) rectangle ++(1,1); \node at (2.5,-10.5) {0};
\filldraw[fill=white,draw=black!30] (3,-11) rectangle ++(1,1); \node at (3.5,-10.5) {2};
\filldraw[fill=white,draw=black!30] (4,-11) rectangle ++(1,1); \node at (4.5,-10.5) {0};
\filldraw[fill=white,draw=black!30] (5,-11) rectangle ++(1,1); \node at (5.5,-10.5) {3};
\filldraw[fill=white,draw=black!30] (6,-11) rectangle ++(1,1); \node at (6.5,-10.5) {1};
\filldraw[fill=white,draw=black!30] (7,-11) rectangle ++(1,1); \node at (7.5,-10.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (8,-11) rectangle ++(1,1); \node at (8.5,-10.5) {0};
\filldraw[fill=cC,draw=black!30] (9,-11) rectangle ++(1,1); \node at (9.5,-10.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (10,-11) rectangle ++(1,1); \node at (10.5,-10.5) {1};
\filldraw[fill=white,draw=black!30] (11,-11) rectangle ++(1,1); \node at (11.5,-10.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (12,-11) rectangle ++(1,1); \node at (12.5,-10.5) {1};
\filldraw[fill=cC,draw=black!30] (0,-12) rectangle ++(1,1); \node at (0.5,-11.5) {\bfseries 4};
\filldraw[fill=cC,draw=black!30] (1,-12) rectangle ++(1,1); \node at (1.5,-11.5) {0};
\filldraw[fill=cC,draw=black!30] (2,-12) rectangle ++(1,1); \node at (2.5,-11.5) {3};
\filldraw[fill=cC,draw=black!30] (3,-12) rectangle ++(1,1); \node at (3.5,-11.5) {3};
\filldraw[fill=cC,draw=black!30] (4,-12) rectangle ++(1,1); \node at (4.5,-11.5) {3};
\filldraw[fill=cC,draw=black!30] (5,-12) rectangle ++(1,1); \node at (5.5,-11.5) {3};
\filldraw[fill=cC,draw=black!30] (6,-12) rectangle ++(1,1); \node at (6.5,-11.5) {\bfseries 4};
\filldraw[fill=cC,draw=black!30] (7,-12) rectangle ++(1,1); \node at (7.5,-11.5) {0};
\filldraw[fill=cC,draw=black!30] (8,-12) rectangle ++(1,1); \node at (8.5,-11.5) {3};
\filldraw[fill=cC,draw=black!30] (9,-12) rectangle ++(1,1); \node at (9.5,-11.5) {3};
\filldraw[fill=white,draw=black!30] (10,-12) rectangle ++(1,1); \node at (10.5,-11.5) {1};
\filldraw[fill=white,draw=black!30] (11,-12) rectangle ++(1,1); \node at (11.5,-11.5) {2};
\filldraw[fill=white,draw=black!30] (12,-12) rectangle ++(1,1); \node at (12.5,-11.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (0,-13) rectangle ++(1,1); \node at (0.5,-12.5) {2};
\filldraw[fill=white,draw=black!30] (1,-13) rectangle ++(1,1); \node at (1.5,-12.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (2,-13) rectangle ++(1,1); \node at (2.5,-12.5) {1};
\filldraw[fill=white,draw=black!30] (3,-13) rectangle ++(1,1); \node at (3.5,-12.5) {2};
\filldraw[fill=white,draw=black!30] (4,-13) rectangle ++(1,1); \node at (4.5,-12.5) {2};
\filldraw[fill=white,draw=black!30] (5,-13) rectangle ++(1,1); \node at (5.5,-12.5) {2};
\filldraw[fill=white,draw=black!30] (6,-13) rectangle ++(1,1); \node at (6.5,-12.5) {2};
\filldraw[fill=white,draw=black!30] (7,-13) rectangle ++(1,1); \node at (7.5,-12.5) {\bfseries 4};
\filldraw[fill=white,draw=black!30] (8,-13) rectangle ++(1,1); \node at (8.5,-12.5) {1};
\filldraw[fill=white,draw=black!30] (9,-13) rectangle ++(1,1); \node at (9.5,-12.5) {3};
\filldraw[fill=white,draw=black!30] (10,-13) rectangle ++(1,1); \node at (10.5,-12.5) {1};
\filldraw[fill=white,draw=black!30] (11,-13) rectangle ++(1,1); \node at (11.5,-12.5) {2};
\filldraw[fill=white,draw=black!30] (12,-13) rectangle ++(1,1); \node at (12.5,-12.5) {3};
\end{tikzpicture}
\caption{A token pile on the $13\times13$ board with leak-safe period $360$. The shaded circuits have lengths $30$, $18$ and $24$ and carry $5$, $3$ and $4$ waves. Cells in bold are about to fire. Every cell fires $60$ times per period.}\label{fig:thirteen}
\end{figure}

\FloatBarrier
\subsection{Packing adjacent circuits}\label{sec:dense}

To obtain the leading constant we let several circuits run side by side. The difficulty is at a turn. In the straight part two adjacent circuits can keep a phase difference of three indefinitely. To preserve it after a turn we arrange for their path lengths through the turn to differ by a multiple of six.

\begin{lemma}\label{lem:bundle}
Fix $B,m\ge1$ and $W\ge3$, all integers. Put $H=2B+4$ and $C=12B+5$. Let $k_0,\ldots,k_{B-1}$ be integers with $k_{i+1}-k_i\ge4$ and set
\[
 D_i=3k_i-mW-(m-1)C-6-7i.
\]
If $D_0\ge3$, there is an admissible family of lengths $6k_i$ in a rectangle of height $mH-2$ and width
\[
 W+1+2\max\{10B-2,D_{B-1}\}.
\]
\end{lemma}
\begin{proof}
Use zero-based rows, and columns $0,\ldots,W$ with extra space on either side. As in Figure~\ref{fig:bundle}, each of $m$ horizontal bands contains two rows for circuit $i$, numbered
\[
 T_{ti}=tH+B-1-i,\qquad U_{ti}=tH+B+2+i
 \qquad(0\le t<m,\ 0\le i<B).
\]
Use all $W$ horizontal edges on each such row. To join two rows on one side at \emph{depth} $e$, extend both by $e$ edges on that side and connect their ends vertically. The join has length $2e$ plus the row difference.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.235cm,y=-0.235cm,line join=round]
\fill[black!5] (0,-1) rectangle (17,14);
\foreach \x in {0,17} \draw[black!40,dashed] (\x,-1)--(\x,14);
\foreach \i/\col in {1/blue!65!black,0/orange!85!black}{
 \pgfmathtruncatemacro{\a}{1-\i}
 \pgfmathtruncatemacro{\b}{4+\i}
 \pgfmathtruncatemacro{\c}{9-\i}
 \pgfmathtruncatemacro{\d}{12+\i}
 \pgfmathtruncatemacro{\e}{-3-5*\i}
 \pgfmathtruncatemacro{\f}{30+5*\i}
 \pgfmathtruncatemacro{\g}{25-5*\i}
 \draw[\col,very thick] (\e,\a)--(\f,\a)--(\f,\d)--(\e,\d)--(\e,\c)--(\g,\c)--(\g,\b)--(\e,\b)--cycle;
}
\draw[<->] (0,-2)--node[above]{$W$}(17,-2);
\node[below,font=\small] at (8,14) {straight runs};
\node[below,font=\small] at (26,14) {turn};
\end{tikzpicture}
\caption{Two circuits in two bands, $W=17$, $(k_0,k_1)=(24,28)$. The first and last joins are on the left. The two joins on the right contribute a total length independent of the circuit.}\label{fig:bundle}
\end{figure}

For $t=0,\ldots,m-2$ join bands $t,t+1$ on the right for $t$ even and on the left for $t$ odd. Use the following depths.
\[
\begin{array}{c|c|c}
\text{rows joined}&\text{depth}&\text{row difference}\\\hline
 T_{ti},U_{t+1,i}&3+5(B+i)&H+3+2i\\
 U_{ti},T_{t+1,i}&3+5(B-1-i)&H-3-2i
\end{array}
\]
On the left of band zero join its two rows of index $i$ at depth $3+5i$. On the unused side of band $m-1$ join its two rows at depth $D_i$. When $m=1$ the first and last joins lie on opposite sides of the same band. Starting east on $T_{0i}$, we pass through the bands in order, change rows at the last join and return through the other row in each band. The two joins between successive bands have lengths $H+9+10B+12i$ and $H-7+10B-12i$, which sum to $2C$. The first and last joins together contribute $2(6+7i+D_i)$. Including $2mW$ straight edges gives length $6k_i$.

\emph{Separation.} On either side, the joins split into groups on disjoint row intervals separated by at least two unused rows. Within each group the row pairs are concentric, with the innermost rows at least three apart. The depths increase outwards by at least five, since $D_{i+1}-D_i\ge5$. Thus the paths are disjoint. A vertical segment touches no other join except for possible adjacency at its endpoints to a horizontal run in the next row. Indeed the enclosing verticals are at least five columns farther out, and runs of smaller depth stop at least five columns earlier. All contacts between circuits are therefore between parallel runs on consecutive rows, and no circuit has a chord.

An unused cell has at most one horizontal neighbour on the paths. In its row the verticals beyond a run are isolated and spaced at least five columns from the run and one another. It also has at most one vertical neighbour on the paths. To see this, slice a group at a fixed depth. The row pairs still present are an outer portion of the nested pairs, with the middle interval filled if the slice meets a vertical. Gaps between consecutive occupied blocks have at least two rows, both within and between groups. The same holds in the straight part.

\emph{Phases.} Start the consecutive numbering on $T_{0i}$ at column zero with a common constant plus $3i$, choosing the constant to give the correct parity. As $i$ increases by one, the first join grows by $12$ edges and the two joins at each turn change by $12$ and $-12$ edges, respectively. At the last join the difference is $2(D_{i+1}-D_i)+2=6(k_{i+1}-k_i)-12$. Hence at corresponding starts of all straight runs the difference stays three modulo six. This persists along their common horizontal extent, including the extensions, since the directions agree. These are all the contacts, so the family is admissible.
\end{proof}

\begin{theorem}\label{thm:dense}
For every $0<c<1/\sqrt3$ and all sufficiently large $n$, there is a leak-safe token cycle on the $n\times n$ board of period at least $\exp(c n\sqrt{\log n})$.
\end{theorem}
\begin{proof}
Choose $c<c'<1/\sqrt3$, then fix $B$ large enough that
\[
 3(c')^2(1+2/B)<1.
\]
Put $K=\lfloor c'n\sqrt{\log n}\rfloor$. Use primes between $n$ and $K$. Divide them in increasing order into blocks of $2B$, dropping a final incomplete block and any block of span greater than $\sqrt n$. The latter blocks number at most $K/\sqrt n$ since their intervals are disjoint. By the prime number theorem the retained primes have sum of logarithms $(1+o(1))K$, since the primes up to $n$ contribute $O(n)$ and the discarded blocks cost $O_B((1+K/\sqrt n)\log K)=o(K)$.

Split each retained block into its odd and even positions to obtain two lists $k_0<\cdots<k_{B-1}$, each with gaps at least four. For each list put $U=n-\lceil 10\sqrt n\rceil$ and take
\[
 m=\lceil 3k_0/U\rceil,\qquad
 W=\left\lfloor\frac{3k_0-(m-1)C-9}{m}\right\rfloor.
\]
Uniformly over the lists we have $m=O(\sqrt{\log n})$ and $3\le W\le U$ for large $n$, since $k_0\ge n$. The remainder on division by $m$ in the definition of $W$ is $D_0-3$, so $3\le D_0<3+m$. The span bound gives $D_{B-1}<3+m+3\sqrt n$. Thus the width in Lemma~\ref{lem:bundle} is at most $U+6\sqrt n+O_B(m)<n$ for large $n$.

Stack these rectangles with two free rows between successive ones. Since $Bk_0\le \sum_{i=0}^{B-1} k_i$ in each list, the total height including the free rows is at most
\[
 \sum_{\rm lists} mH
 \le \frac{3H}{BU}\sum_{p\le K,\ p\ \mathrm{prime}}p+O_B(\pi(K))
 =\bigl(3(c')^2(1+2/B)+o(1)\bigr)n,
\]
using $\sum_{p\le K}p\sim K^2/(2\log K)$ over primes. The choice of $B$ makes this less than $n$ for large $n$. Translate the phases in each rectangle by a common constant if needed to respect the board colours. Proposition~\ref{prop:family} gives six times the product of the retained primes as the period, proving the claim.
\end{proof}

\section{Exact maximum for edge reversal}\label{sec:upper}

We first determine which vertices control the period. The argument works on any finite connected simple graph $G$ with $N\ge2$ vertices. It is a direct version of the critical graph argument in max-plus algebra (compare \cite[Thm.~2.2]{NCB}). It also removes the covering hypothesis in the equality statement of \cite[Cor.~6]{MMZ}.

\subsection{The period on the critical cycles}

If the initial orientation has a directed cycle, none of its vertices can ever fire. Firings at the ends of each edge alternate, so by connectivity every vertex fires only finitely often. The eventual period is then one. We henceforth assume the orientation is acyclic. It stays acyclic since each reversed sink becomes a source. There is always a sink. In the eventual periodic orbit every vertex therefore fires the same positive number $f$ of times per period $P$, by alternation. Firing sets determine the orientation since each edge points towards its next firing end. Thus the orientations, firing sets and token heights have the same minimal period.

Start at a state on this orbit, extend it periodically to all integer times, and index the firing times $x_v(k)$ so that $x_v(1)$ is the first nonnegative one. Write $\lambda=P/f$ for the mean time per firing. For each ordered adjacent pair put $\theta_{uv}=1$ if the edge initially points at $v$ and $0$ otherwise. Then
\begin{equation}\label{eq:maxplus}
 x_v(k)=1+\max_{u\sim v}x_u(k-\theta_{uv}),\qquad
 x_v(k+f)=x_v(k)+P.
\end{equation}
Indeed, the displayed neighbour firings are the ones immediately preceding $v$'s $k$th firing on the respective edges. The last of them makes $v$ a sink for the next round.

For a directed walk $W$ in the graph with both directions available, let $b(W)$ be the sum of $\theta$ along it. A closed walk has the same $b$ before and after reversing a sink, as its arrivals and departures there balance. Every nonempty closed walk has $b>0$ by acyclicity. We count a traversal of one edge and back as a cycle of length two.

\begin{lemma}\label{lem:critical}
We have $\lambda=\max_C |C|/b(C)$ over simple directed cycles. Call the maximizing cycles \emph{critical}. Along each arc $u\to v$ of such a cycle the firing set of $v$ is that of $u$ shifted by one round. The global period equals the least common multiple of the minimal firing periods on the critical cycles.
\end{lemma}
\begin{proof}
Following the inequalities in \eqref{eq:maxplus} around a closed walk $W$ based at $v$ gives
\[
 x_v(k)-x_v(k-b(W))\ge |W|.
\]
Since $x_v(k)-\lambda k$ is $f$-periodic, averaging over $f$ consecutive indices gives $\lambda b(W)\ge |W|$. In case of equality every step is tight for every index, since all the individual slacks are nonnegative and $f$-periodic. In particular all arcs of a critical walk transmit firings with delay one, and splitting the walk at repeated vertices gives only critical cycles.

From any firing, trace backwards through maximizing neighbours in \eqref{eq:maxplus}. Eventually a pair $(v,k\bmod f)$ repeats. The intervening walk in forward order has total index change a multiple of $f$, so by the second identity in \eqref{eq:maxplus} its length is exactly $\lambda b(W)$. This proves the maximum formula and shows that every such backward path reaches a critical vertex.

Let $D$ be the least common multiple in the statement. Clearly $D\mid P$. A critical vertex fires $a=D/\lambda$ times in $D$ rounds, so $a$ is an integer and $x_v(k+a)=x_v(k)+D$ there. For any other vertex follow a maximizing path backwards from $(v,k+a)$ to a critical vertex. Subtract $a$ from all indices along this path. The endpoint time decreases by $D$, and the shifted path gives a lower bound for $x_v(k)$, hence $x_v(k+a)\le x_v(k)+D$. Starting instead at $(v,k)$ and adding $a$ gives the reverse inequality. Thus $D$ is a period everywhere.
\end{proof}

\begin{corollary}\label{cor:schedule}
Suppose a periodic schedule of period $D$ with mean time $\mu$ per firing has a cycle on which successive firing sets differ by a shift of one as in Lemma~\ref{lem:noninterference}. Then every vertex on a critical cycle fires on schedule from time zero, and the eventual period divides $D$. Both conclusions remain true if, before time zero, we reverse sinks outside all critical cycles.
\end{corollary}
\begin{proof}
The schedule defines an acyclic orientation by first firing times. Its indexed times satisfy the inequalities in \eqref{eq:maxplus} with $\ge$ in place of the first equality. Thus $\mu b(C)\ge |C|$ for every cycle, with equality on the specified one. By invariance of $b$ and Lemma~\ref{lem:critical}, $\lambda=\mu$. Every critical cycle therefore has equality also in the schedule. All inequalities on it are tight for every index, so the scheduled sets shift by one. Lemma~\ref{lem:noninterference} now applies to every critical cycle. If there are preliminary reversals, count them as the first actual firings at their vertices, at negative times. The induction excluding late firings is unchanged, since these firings have already occurred. The induction excluding early firings uses only edges of the critical cycle, none of which has been reversed. Hence all critical firing periods divide $D$, which suffices by Lemma~\ref{lem:critical}.
\end{proof}

\subsection{Counting vertices and joining cycles}

Let $g(m)$ be Landau's function, the largest least common multiple of positive integers with sum at most $m$, with $g(0)=1$. Equivalently one can take pairwise coprime prime powers greater than one, with the empty product equal to one. Indeed splitting a number into its relatively prime prime-power factors does not increase the sum, and we need keep only the highest power of each prime. Put
\[
 M_s(N)=\max_{s\le p\le N}p\,g(\lfloor N/p\rfloor),
\]
taking an empty maximum as zero. Let $P^*(N)$ denote the largest period over all orientations of connected simple graphs on $N$ vertices.

\begin{theorem}\label{thm:upper}
For every $N\ge3$,
\[
 \boxed{P^*(N)=\max\{M_4(N),\;3g(\lfloor (N-1)/3\rfloor)\}.}
\]
For $N=2$ the maximum is two.
\end{theorem}
\begin{proof}
\emph{The vertex count.} A two-edge return gives $\lambda\ge2$. If $\lambda=2$ every such return is critical, giving period two. Otherwise write $\lambda=p/q$ in lowest terms, so $p\ge3$. Group critical cycles by chains of vertex intersections. All vertices in one group have the same minimal firing period, since a shift preserves the period. Choose one cycle per group. These cycles are disjoint, and their lengths and local periods have the form
\begin{equation}\label{eq:budget}
 L_i=pj_i,\qquad d_i=pa_i\mid L_i,\qquad
 \sum_i pj_i\le N,\qquad P=p\lcm_i a_i .
\end{equation}
Indeed, going round the cycle shifts the firing set by $L_i$, and $d_i/\lambda$ is an integer. The last identity follows from Lemma~\ref{lem:critical}. As $a_i\le j_i$, we have $\sum_i a_i\le\lfloor N/p\rfloor$. For $p\ge4$ this gives $P\le M_4(N)$.

\emph{The extra vertex at $p=3$.} Here $q=1$. If $P\le N$ the desired bound holds, using $p=N$ in $M_4$ when $N\ge4$. Otherwise we claim that $\lcm_i a_i$ can be represented with sum at most $\lfloor(N-1)/3\rfloor$. The only possible obstruction is that $3\sum_i a_i=N$ and no saving is possible on splitting into prime powers, discarding ones and removing redundant powers. Then $a_i=j_i$ are pairwise coprime prime powers greater than one and the selected cycles cover $G$. There are at least two cycles since $P>N$.

Each of their vertices fires in at least two residue classes modulo three. Otherwise the mean spacing three would force period three. By connectivity there is an edge between two selected cycles. Its endpoints share a firing residue modulo three, and their periods have gcd three. The Chinese remainder theorem now gives a simultaneous firing, which is impossible on an edge. This proves the claim.

\emph{Attainment.} For $p\ge4$ take a list $a_i$ realizing $g(\lfloor N/p\rfloor)$, using the singleton $1$ if necessary. On disjoint cycles of lengths $pa_i$ schedule vertex $r$ at
\[
 r+pj+\mathbf1_{\{a_i\mid j\}},\qquad j\in\Z.
\]
The gaps are at least $p-1$ and the minimal period is $pa_i$, by the unique long gap per block when $a_i>1$. Join vertex zero on the first cycle to vertex two on each other cycle. Their windows $[pj,pj+1]$ and $[pj+2,pj+3]$ alternate strictly. Thus the cycles retain their full periods by Lemma~\ref{lem:noninterference}.

For $p=3$ and $N\ge4$ take a list realizing $g(\lfloor(N-1)/3\rfloor)$ and the same schedules. As in the construction of Kiwi et al.\ \cite{Kiwi}, add a common neighbour of the zero vertices. Schedule it at $3j+2$, strictly between their consecutive windows. In either construction use any spare vertices for a pendant path, scheduling each new vertex one round after its predecessor. All gaps are at least two, so this preserves alternation. These schedules give the required lower bounds. A triangle realizes three for $N=3$.
\end{proof}

\begin{corollary}\label{cor:kiwi}
We have $\log P^*(N)\sim\sqrt{N\log N/3}$.
\end{corollary}
\begin{proof}
Apply Landau's estimate $\log g(m)\sim\sqrt{m\log m}$ \cite{Landau} to Theorem~\ref{thm:upper}, using $M_4(N)\le N g(\lfloor N/4\rfloor)$. In particular the graphs of \cite{Kiwi} already attain the leading constant. For primes up to $x$ they have $1+3\sum_{p\le x}p\sim 3x^2/(2\log x)$ vertices and log period at least $\sum_{p\le x}\log p\sim x$ by the prime number theorem.
\end{proof}

For instance $P^*(15)=15$, whereas $M_3(15)=18$. The common neighbour allows period $18$ at $N=16$. The examples of \cite{Kiwi} with $N=31,52$ also attain the exact maximum, respectively $90$ and $630$.

\subsection{Rigidity at four rounds per firing}

\begin{theorem}\label{thm:gridupper}
On a rectangular board with $N$ cells, the period of a token pile belongs to $\{1,2,4\}$ or lies between $5$ and $M_6(N)$. If the mean time per firing is $\lambda=4$, the period is exactly four.
\end{theorem}
\begin{proof}
We may assume the orientation is acyclic. For a simple grid cycle $C$ traversed clockwise, $2b(C)-|C|$ is the sum of the same quantities on its enclosed unit squares, by cancellation of interior edges. If all squares have $b=2$, then $\lambda=2$ and the period is two. Otherwise some square has $b=1$ in one direction, since $b=0$ is impossible. Thus $\lambda\ge4$.

Suppose $\lambda=4$. In each group of intersecting critical cycles choose a shortest cycle $C$, breaking ties by least enclosed area. We show it is a unit square. At a convex corner $u,v,w$ let $z$ be the opposite vertex of the interior unit square. If this square is unbalanced ($b\ne2$), it is critical in one direction and belongs to the group, proving the assertion by minimality. Otherwise the two paths $u,v,w$ and $u,z,w$ have equal token sums, since reversing either path replaces its sum $b$ by $2-b$. Replacing the first by the second gives a critical closed walk of the same length. If $z$ already lies on $C$, splitting at $z$ gives shorter critical cycles in the same group. Otherwise we have cut off one square, contradicting minimal area. Thus each group contains a critical square. Its local period divides four and is a multiple of four by \eqref{eq:budget}, so Lemma~\ref{lem:critical} gives global period four.

Finally let $\lambda=p/q>4$. Then $P=\lambda f>4$. All selected lengths in \eqref{eq:budget} are even and divisible by $p$, hence divisible by $s=\lcm(2,p)\ge6$. The period divides their least common multiple, which is at most $s g(\lfloor N/s\rfloor)\le M_6(N)$.
\end{proof}

\begin{corollary}\label{cor:grid}
Let $P(n)$ be the largest period of a token pile on the $n\times n$ board, and $P_{\rm safe}(n)$ the largest among leak-safe token cycles. Then
\[
 \log P_{\rm safe}(n)\sim\log P(n)\sim \frac{n\sqrt{\log n}}{\sqrt3}.
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:dense} gives the lower bound. For the upper bound apply Theorem~\ref{thm:gridupper} with $N=n^2$. By Landau's estimate, $\log M_6(N)\le\log N+\log g(\lfloor N/6\rfloor)\sim\sqrt{N\log N/6}=n\sqrt{(\log n)/3}$.
\end{proof}

\begin{example}\label{ex:nine}
On a $9\times9$ board take the boundaries of the rectangles with opposite corners $(1,1),(9,8)$ and $(2,3),(8,6)$. Number them clockwise from the upper left starting at $0$ and $5$, respectively. Their lengths are $30$ and $18$. Along the top and bottom contacts the numbers differ by three modulo six. The only off-circuit cells with more than two circuit neighbours are $(2,2),(2,7),(8,2),(8,7)$. At each, the inner neighbour repeats one of the two outer residues. Thus Proposition~\ref{prop:family} gives period $90>81$.
\end{example}

\section{Open questions}

\begin{question}
What is the maximal period over \emph{all} leak-safe piles? The logarithm is at least $(1/\sqrt3-o(1))n\sqrt{\log n}$ and at most $n^2\log 8$. Can the extra grains above the minimum in Remark~\ref{rem:minmass} change the order of growth? The period-$6$ pile of Example~\ref{ex:two} has $27$ grains, whereas token piles on the $3\times3$ board have $24$.
\end{question}
\begin{question}
What is the smallest $n$ for which some leak-safe cycle has period greater than $n^2$? It lies between $4$ and $9$ by the small searches and Example~\ref{ex:nine}. For token piles it lies between $7$ and $9$, since the last step of Theorem~\ref{thm:gridupper} uses only even $s\ge6$, and $s g(\lfloor N/s\rfloor)\le N$ for such $s$ when $N\in\{4,9,16,25,36\}$ and $s\le N$ (use $g(j)\le j$ for $1\le j\le4$ and $g(6)=6$).
\end{question}
\begin{question}
Let two grains be added to the all-$3$ pile at cells of opposite colours. For a uniformly random initial leak, is the probability of a period greater than $2$ positive for every $n\ge3$ and every such pair? Which long periods can be reached from the all-$3$ pile by adding few grains?
\end{question}

\appendix
\section{Computations}\label{sec:computations}
\paragraph{Small boards.}
For $n=2$ and $n=3$ we enumerated all piles satisfying $0\le h(v)\le d(v)+3$. This gives $1\,296$ and $24\,893\,568$ states, respectively. The set is closed under the lossless update and contains every cycle of period greater than one by Lemma~\ref{lem:height}. We followed the unique successor of each state until reaching a previously visited state. On each new cycle of even period we recorded $t-\kappa(v)\bmod 2$ for every perimeter firing. The cycle is leak-safe exactly when one residue is absent.

\paragraph{Two added grains.}
For Table~\ref{tab:two} we started from all unordered pairs of additions, allowing repetition, and all eight initial leak positions. At each state we tested the lossless continuation, tracking the height vector and the leak colour. If a perimeter cell of the current leak colour fired, we ended the test and retained both random transitions from the original state. If the pile stabilized or the tracked pair repeated first, the outcome was determined for every future leak path. We marked the state as terminal and recorded stability or the least period of the heights. This stopped chain has $143\,056$ reachable states.

Reachability of the terminal states determines the exact zeros. For each outcome we initialized its probability to one at terminal states of that type and zero elsewhere. At every iteration we replaced each nonterminal value by the mean of its two successor values from the preceding iteration, rounding down to a multiple of $2^{-56}$. These values are lower bounds by induction. After $250$ iterations we averaged over the eight starting positions for each pair of additions. The five lower bounds then summed to within $86/(8\cdot2^{56})$ of one. Adding the missing probability to any one bound gives an upper bound that rounds to the same displayed value.

\section*{AI assistance}
Claude (Anthropic) and ChatGPT (OpenAI) assisted with some of the mathematical arguments, literature review, all code and drafting.

\end{document}